%% file: geometric_kuramoto_annealing.tex
\documentclass[aps,pre,twocolumn,10pt,groupedaddress,nofootinbib,floatfix]{revtex4-2}
\usepackage{amsmath,amssymb}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}
\usetikzlibrary{arrows.meta}

\begin{document}
\title{Geometric landscape annealing of oscillator-based Ising machines}
\author{Matt Bowring}
\affiliation{Purdue University\\
\href{mailto:mbowring@purdue.edu}{\textnormal{\texttt{mbowring@purdue.edu}}}}
\date{\today}
\begin{abstract}
Physical Ising machines encode combinatorial optimization in coupled
nonlinear dynamics. Understanding how their evolving landscapes shape annealing outcomes remains
a central challenge. We develop a geometric landscape description of the
oscillator Ising machine for
the Sherrington--Kirkpatrick spin glass. A generalized cavity method reduces
the phase network to a self-consistent single-oscillator problem,
while a Hessian resolvent closure estimates collective stability.
Energy-resolved complexity predicts the exponential growth of the mean
number of binary minima with system size, their energy-dependent onset,
and dominant energies. Numerical experiments test the equilibrium predictions
and distinguish the appearance of stable binary states from completion
of phase locking during annealing. This extends geometric landscape
annealing to phase-based Ising machines, providing equilibrium benchmarks
for dynamical state selection.
\end{abstract}
\maketitle

\section{Introduction}

An oscillator Ising machine (OIM) is a network of coupled phase oscillators in
which second-harmonic injection locking favors the phases $0$ and
$\pi$~\cite{wang2019}. The couplings encode an Ising objective for
combinatorial optimization~\cite{lucas2014}. With disordered, frustrated
couplings, increasing the locking strength deforms the unlocked XY-glass
landscape toward one that favors binary Ising configurations.

Existing analyses classify equilibria and relate the stability of each binary
configuration to a spectral threshold of its signed
Laplacian~\cite{erementchouk2022,cheng2024}. Binary configurations are
equilibria at every locking strength, although the ground state need not
stabilize first~\cite{erementchouk2022}. Statistical analyses also
relate Ising energy to moments of the Hessian spectrum in random
ensembles~\cite{allibhoy2025}. These criteria motivate an energy-resolved
description of the stable population and a comparison with the states
selected by annealing.

Landscape complexity provides a framework for counting metastable states in
spin glasses, including models with uniaxial
anisotropy~\cite{braymoore1980,roberts1983}. Complementary work modifies
Kuramoto-based OIM dynamics through heterogeneous injection-locking
strengths, which can preferentially stabilize low-energy
configurations~\cite{allibhoy2025}. Broader extensions of coupled phase
oscillators include associative memory, learning through adaptive couplings,
and dynamical implementations of attention~\cite{allibhoy2026survey}.
For amplitude-based coherent Ising machines (CIMs),
\emph{geometric landscape annealing} uses
random-matrix resolvents and the generalized cavity method to follow the
curvature and abundance of equilibria as the gain
increases~\cite{yamamura2023,ghimenti2025}.

We extend geometric landscape annealing to phase oscillators with
Sherrington--Kirkpatrick (SK) couplings through a periodic cavity construction
that links single-oscillator response to collective Hessian spectra.
Energy-resolved complexity connects individual stability
thresholds to the abundance and marginality of binary minima, while
global-energy bounds constrain when the lowest minimum becomes binary.
Figure~\ref{fig:phase-diagram} brings these results together as an evolving
landscape, providing the equilibrium picture against which we compare the
states selected by numerical annealing.

\begin{figure*}[!tp]
\centering
\scalebox{0.9}{\input{oim_phase_diagram}}
\caption{\textbf{Overview of the evolving OIM landscape.}
Each snapshot locates global minima (black wells) and typical local minima
(gray wells) by their energy density $E$ and binary alignment $q_2$.
Marginal populations have a vanishing large-$N$ Hessian gap (broad dashed
wells); rigid minima have a positive gap (narrow solid wells).
(a)~At weak locking, both populations are nonbinary (Type~III).
(b)~Above the predicted onset $K_s^{\Sigma}$, stable binary minima
(Type~I, $q_2=1$) coexist with nonbinary minima. The global minimum becomes
binary at $K_s^{g}$, while nonbinary local minima may persist.
Stronger locking stiffens the binary ground state, while newly stabilized
binary minima keep the typical population marginal.
Well widths and threshold spacing are schematic.}
\label{fig:phase-diagram}
\end{figure*}

\section{OIM dynamics and equilibrium structure}
\label{sec:model}

For $N$ identical oscillators with symmetric couplings $J_{ij}=J_{ji}$
($J_{ii}=0$), the phases in the rotating frame obey
\begin{equation}
\dot\theta_i=-K_c\sum_{j\ne i}J_{ij}\sin(\theta_i-\theta_j)
             -K_s\sin(2\theta_i),
\label{eq:ik-dynamics}
\end{equation}
where $K_c>0$ is the coupling strength and $K_s\ge0$ the strength of
second-harmonic injection locking.

Equation~\eqref{eq:ik-dynamics} is gradient descent
$\dot{\boldsymbol\theta}=-\nabla E_{\mathrm{tot}}(\boldsymbol\theta)$ on the torus
$\mathbb T^N$~\cite{wang2019}, with total energy
\begin{equation}
E_{\mathrm{tot}}(\boldsymbol\theta)
=-K_c\sum_{i<j}J_{ij}\cos(\theta_i-\theta_j)
-\frac{K_s}{2}\sum_i\cos(2\theta_i).
\label{eq:potential}
\end{equation}
At binary phases $\boldsymbol\theta_{\boldsymbol x}\in\{0,\pi\}^N$, which encode
Ising spins $x_i=\cos\theta_i\in\{-1,1\}$, the total energy reduces to
\begin{equation}
E_{\mathrm{tot}}(\boldsymbol\theta_{\boldsymbol x})=K_cH(\boldsymbol x)-\frac{NK_s}{2},
\label{eq:binary-energy}
\end{equation}
where $H(\boldsymbol x)=-\tfrac12\boldsymbol x^{\mathsf T}J\boldsymbol x$ is the
Ising energy. Denote its ground state by $\boldsymbol x_{\mathrm{gs}}$ and
its minimum by $H_{\min}=H(\boldsymbol x_{\mathrm{gs}})$.

For the SK ensemble~\cite{sherrington1975}, the independent off-diagonal
couplings satisfy $J_{ij}\sim\mathcal N(0,1/N)$ for $i<j$. The Ising
ground-state energy density approaches $H_{\min}/N\simeq-0.7632$
as $N\to\infty$~\cite{parisi1980,yamamura2023}.

The Hessian $B=\nabla^2E_{\mathrm{tot}}(\boldsymbol\theta)$ determines the local
curvature,
\begin{equation}
B(\boldsymbol\theta)=-K_cL(\boldsymbol\theta)+2K_s\operatorname{diag}(\cos2\theta_i),
\label{eq:hessian}
\end{equation}
where $L$ is the signed Laplacian with off-diagonal entries
$L_{ij}=J_{ij}\cos(\theta_i-\theta_j)$ and zero row sums.
Equilibria with $B\succ0$ are strict, asymptotically stable minima.
Let $\mathcal S_b$ and
$\mathcal S_q$ denote the sets of oscillators with binary phases in
$\{0,\pi\}$ and quadrature phases in $\{\pi/2,3\pi/2\}$. Equilibria fall into
three types~\cite{cheng2024}:

\begin{itemize}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\item Type~I (binary or quadrature). Every oscillator is in
$\mathcal S_b$, or every oscillator is in $\mathcal S_q$. Both remain
equilibria at every $K_s$; quadrature equilibria are unstable for $K_s>0$.
\item Type~II (mixed quadrant phases). Every oscillator is in
$\mathcal S_b$ or $\mathcal S_q$ and both are nonempty. These equilibria are
always unstable.
\item Type~III (non-quadrature). At least one phase lies off the four
quadrant phases.
\end{itemize}

A binary configuration $\boldsymbol\theta_{\boldsymbol x}$ has a
positive-definite Hessian when
locking exceeds its \emph{stability threshold}~\cite{erementchouk2022,cheng2024}
\begin{equation}
K_s>K_s^{c}(\boldsymbol\theta_{\boldsymbol x})
:=\frac{K_c\lambda_{\max}(L(\boldsymbol\theta_{\boldsymbol x}))}{2}\ge0.
\label{eq:binary-stability}
\end{equation}
We denote by $K_s^{g}$ the
global binarization boundary, where a binary ground state first becomes
a global minimum of the OIM landscape. It can stabilize before reaching
this boundary.

\section{Geometric landscape of equilibrium populations}
\label{sec:geometry}

We set $K_c=1$, measuring time in units of $K_c^{-1}$ and locking strength
in units of $K_c$. The control parameter $K_s$ then plays the role of
the pump gain in the CIM~\cite{yamamura2023}. We first connect population
parameters to local response and collective curvature, then follow
critical points, local minima, and global minima as locking increases.

\subsection{Order parameters of statistical ensembles}
\label{sec:methods}

A configuration is described by its energy density $E=E_{\mathrm{tot}}/N$
and its alignment with the binary phases,
\begin{equation}
q_2(\boldsymbol\theta)=\frac{1}{N}\sum_{i=1}^N\cos(2\theta_i),
\label{eq:q2}
\end{equation}
with $q_2=1$ for binary states. The normalized Morse
index $r$ is the fraction of negative Hessian eigenvalues, and the gap
$\lambda_{\min}$ is the smallest eigenvalue. A minimum population is
\emph{marginal} when its gap vanishes as $N\to\infty$ and \emph{rigid}
when the limiting gap is positive.

The abundance of a population is measured by the complexity
$\Sigma=N^{-1}\ln\mathbb E_J\#\{\text{equilibria}\}$. We write $\Sigma$ for
the complexity of all critical points, $\Sigma_{\min,N}$ for the exact
finite-$N$ complexity of binary minima, and $\Sigma_{\min}$ for its
large-$N$ approximation. 

Uniform population averages use the \emph{annealed counting measure}:
each equilibrium carries its instance's disorder weight, so instances
contribute in proportion to their equilibrium counts. This differs from
averaging uniformly within equally weighted instances and from dynamical
sampling.

\subsection{Resolvent and cavity methods}
\label{sec:resolvent}

The resolvent $R(z)=(B-zI)^{-1}$ encodes the Hessian spectrum. Its
normalized trace $R_0(z)=N^{-1}\operatorname{Tr}R(z)$ gives the eigenvalue
density by Stieltjes inversion,
\begin{equation}
P(\lambda)=\frac{1}{\pi}\lim_{\eta\downarrow0}
\operatorname{Im}R_0(\lambda+\mathrm i\eta),
\label{eq:density}
\end{equation}
and, for $B\succ0$, the mean local static susceptibility,
\begin{equation}
R_0(0)=\frac1N\operatorname{Tr}B^{-1},
\label{eq:susceptibility}
\end{equation}
which measures the response to small local forces.

We approximate the Hessian by a Wigner-type random matrix
$\widehat B$~\cite{yamamura2023} that retains the diagonal of
Eq.~\eqref{eq:hessian} and has independent centered Gaussian entries
above the diagonal,
\begin{equation}
\widehat B_{ij}\sim\mathcal N(0,C_{ij}),\qquad
C_{ij}=\frac{\cos^2(\theta_i-\theta_j)}{N},
\label{eq:variance}
\end{equation}
for $i<j$, with $\widehat B_{ji}=\widehat B_{ij}$. Neglecting correlations
between these couplings and the diagonal curvatures reduces the
Schur-complement recursion to the vector Dyson
equation~\cite{ajanki2017,ajanki2019},
\begin{equation}
\widehat R_{ii}(z)=\frac{1}{B_{ii}-z-\sum_{j\ne i}C_{ij}\widehat R_{jj}(z)}.
\label{eq:dyson}
\end{equation}
The generalized cavity method closes these equations by removing one
oscillator and treating the field from the remaining network statistically.
Reinserting the oscillator perturbs its neighbors, whose response feeds
back onto its local potential and modifies the effective locking.
Self-consistency requires the resulting phase and curvature distribution
to reproduce the network response used to construct it. For nonbinary
populations, Kac--Rice counting supplies the equilibrium measure by
imposing stationarity and including the Hessian-determinant Jacobian
(Appendix~\ref{app:order-parameters}).

\subsection{Typical critical points}
\label{sec:critical}

\begin{figure*}[tp]
\centering
\includegraphics[width=0.88\textwidth]{geometric_pop_critical.pdf}
\caption{\textbf{Typical critical points of the OIM.} All panels indicate
theoretical results (orange curves) and experimental results (blue histograms
and markers). Details of experimental results are in Appendix~\ref{app:numerics}
and details of theoretical solutions are in Appendix~\ref{app:order-parameters}.
(a)~Phases $\theta_i$,
(b)~Hessian diagonal $B_{ii}$, and
(c)~Hessian eigenspectrum $P(\lambda)$ at increasing locking strength $K_s$ (top to
bottom).
(d)~Alignment $q_2$, (e)~complexity $\Sigma$, (f)~Morse index $r$,
(g)~energy density $E$, and (h)~effective locking $K_s^{\mathrm{eff}}$.
Panels~(d--h) show numerical population parameters (blue circles).
In (h), the applied locking $K_s$ is the reference (orange dotted line).
The theoretical binary-minimum onset $K_s^{\Sigma}$ is also indicated
(vertical gray dashed lines).}
\label{fig:pop-critical}
\end{figure*}

Typical critical points remain balanced saddles (Fig.~\ref{fig:pop-critical}).
The statistical symmetry
$(\theta_i\mapsto\theta_i+\pi/2,\,J\mapsto-J)$ inverts the energy and Hessian,
enforcing $q_2=E=0$ and $r=\tfrac12$ in this population.
The single-oscillator field is therefore isotropic. Its potential changes
from two stationary points to four when locking dominates, and the
complexity rises toward $\ln4$. These Type~III saddles exponentially
outnumber the $2^{N+1}$ binary and quadrature Type~I equilibria.
A balanced population can still oppose local locking: phase weights and
real local responses both change sign under the symmetry, so their
products in the angular response $R_2$ do not cancel.

At strong locking, phases concentrate equally near the binary axes
$\{0,\pi\}$ and quadrature axes $\{\pi/2,3\pi/2\}$. Their mutual couplings vanish in
Eq.~\eqref{eq:hessian}, giving two equal blocks,
\begin{equation}
B(\boldsymbol\theta)\simeq
\begin{pmatrix}
-L_b+2K_s I & 0\\
0 & -L_q-2K_s I
\end{pmatrix},
\label{eq:critical-bands}
\end{equation}
where $L_b$ and $L_q$ are the signed Laplacians on $\mathcal S_b$ and
$\mathcal S_q$. The spectral lobes centered at $\pm2K_s$ eventually separate,
opening a gap around zero without changing the fraction of unstable directions.

\subsection{Typical local minima}
\label{sec:minima}

\begin{figure*}[tp]
\centering
\includegraphics[width=0.88\textwidth]{geometric_pop_minima.pdf}
\caption{\textbf{Typical local minima of the OIM.} All panels indicate
theoretical results (orange curves) and experimental results (blue histograms
and markers). Details of experimental results are in Appendix~\ref{app:numerics}
and details of theoretical solutions are in Appendix~\ref{app:order-parameters}.
(a)~Phases $\theta_i$,
(b)~Hessian diagonal $B_{ii}$, and
(c)~Hessian eigenspectrum $P(\lambda)$ at increasing locking strength $K_s$ (top to
bottom).
(d)~Alignment $q_2$, (e)~gap $\lambda_{\min}$,
(f)~Type~I complexity $\Sigma_{\min}$, (g)~energy density $E$,
and (h)~effective locking $K_s^{\mathrm{eff}}$.
In (d--h), numerical samples distinguish binary minima (Type~I, blue crosses)
and nonbinary minima (Type~III, blue circles).
In (h), the applied locking $K_s$ is the reference (orange dotted line).
The theoretical binary-minimum onset $K_s^{\Sigma}$ is also indicated
(vertical gray dashed lines).}
\label{fig:pop-minima}
\end{figure*}

As locking grows, stable binary Type~I minima join the nonbinary Type~III
population (Fig.~\ref{fig:pop-minima}). The predicted Type~III minima are
exponentially numerous and marginal; along the continued branch, they
become more aligned and lower in energy.
For binary minima, $R_2=R_0$, so the full local
response contributes to the reaction. Nonbinary orientations weight the
responses unequally, allowing partial cancellation. Marginality alone
therefore does not fix how strongly the reaction opposes binary locking.

At a binary equilibrium $\boldsymbol\theta_{\boldsymbol x}$, the Hessian is
\begin{equation}
B(\boldsymbol\theta_{\boldsymbol x})=\operatorname{diag}(h_i)+2K_s I-GJG,
\label{eq:binary-hessian}
\end{equation}
where $G=\operatorname{diag}(x_i)$ and $h_i=\sum_{j\ne i}J_{ij}x_ix_j$ is the
aligned local field. For a fixed binary state, the gap is
\begin{equation}
\lambda_{\min}=2[K_s-K_s^{c}(\boldsymbol\theta_{\boldsymbol x})].
\label{eq:gap-relation}
\end{equation}

The disorder-averaged cumulative count of binary minima is
\begin{equation}
e^{N\Sigma_{\min,N}(K_s)}=\mathbb E_J\,
\#\bigl\{\boldsymbol x:\;K_s^{c}(\boldsymbol\theta_{\boldsymbol x})<K_s\bigr\}.
\label{eq:threshold-law}
\end{equation}
To resolve this count by Ising energy density $\varepsilon=H(\boldsymbol x)/N$,
we estimate the stability cost using the Hessian closure. The uniform
variance $C_{ij}=1/N$ reduces Eq.~\eqref{eq:dyson} to
\begin{equation}
\widehat{R}_0(z)=\frac1N\sum_i\frac{1}{h_i+2K_s-z-\widehat{R}_0(z)},
\label{eq:binary-resolvent}
\end{equation}
whose lower spectral edge gives a closure estimate $\widehat K_s^c$ of the
stability threshold. Conditioning the Gaussian couplings on energy gives
the aligned fields mean $-2\varepsilon$, while their centered law is
independent of $\varepsilon$. The stability cost therefore depends on the
shifted locking coordinate $s=K_s-\varepsilon$, which reparameterizes
$K_s$ relative to the population's Ising energy
(Appendix~\ref{app:typical-populations}).

The Gaussian configuration count still depends separately on
$\varepsilon$, contributing $\ln2-\varepsilon^2$ to the complexity.
Subtracting the stability cost gives the large-$N$ approximation
\begin{equation}
\begin{aligned}
\Sigma_{\min}(\varepsilon,K_s)&=\ln 2-\varepsilon^2-I(K_s-\varepsilon),\\
\Sigma_{\min}(K_s)&=\max_\varepsilon\Sigma_{\min}(\varepsilon,K_s),
\end{aligned}
\label{eq:sigma-min}
\end{equation}
where $I\ge0$ is the minimum relative entropy of a field law satisfying
the closure stability constraint. The maximizing energy
$\varepsilon_*(K_s)$ balances the greater
abundance of higher-energy states against the smaller stability cost of
deeper states. This \emph{dominant energy} controls the predicted annealed
count at exponential order; it need not coincide with the ground-state
energy or the energy selected by annealing.

For Gaussian couplings, a uniform coupling shift acts on the binary
Hessian as a shift of locking (Appendix~\ref{app:binary-counts}),
giving the exact identity
\begin{equation}
\frac{d\Sigma_{\min,N}}{dK_s}=-2\langle\varepsilon\rangle_N ,
\label{eq:complexity-identity}
\end{equation}
where $\langle\varepsilon\rangle_N$ is the mean Ising energy density in the
finite-$N$ annealed counting measure. Within the approximation, stationarity
of Eq.~\eqref{eq:sigma-min} at an interior energy maximum yields the
corresponding slope relation,
\begin{equation}
\frac{d\Sigma_{\min}}{dK_s}=2|\varepsilon_*(K_s)|.
\label{eq:shape}
\end{equation}
As locking admits higher-energy binary states, the dominant Ising energy
rises and complexity approaches $\ln2$.

Equations~\eqref{eq:gap-relation} and~\eqref{eq:threshold-law} link the cumulative
count to the mean gap through the exact relation
\begin{equation}
\langle\lambda_{\min}\rangle_{\mathrm{ann}}
=2\int_0^{K_s} e^{N[\Sigma_{\min,N}(K_s')-\Sigma_{\min,N}(K_s)]}\,dK_s',
\label{eq:marginal-gap}
\end{equation}
which reduces to $1/(N|\langle\varepsilon\rangle_N|)$ when the count
is locally exponential and grows rapidly with $K_s$
(Appendix~\ref{app:binary-counts}). In this regime, newly stabilized states
dominate the count and the mean gap vanishes as $N\to\infty$ at fixed
$K_s$. At fixed $N$, this concentration weakens as the count saturates,
allowing the mean gap to grow.

Finally, the zero contour of the energy-resolved complexity defines the
predicted onset at each energy,
\begin{equation}
\Sigma_{\min}\bigl(\varepsilon,K_s^{\Sigma}(\varepsilon)\bigr)=0,
\label{eq:onset-energy}
\end{equation}
whose minimum over $\varepsilon$ is the predicted \emph{binary-minimum onset}
$K_s^{\Sigma}\simeq0.453$. If the closure reproduces the disorder-averaged
count at exponential order, negative complexity excludes binary minima at
the corresponding energies with high probability.

Locking thus acts as an \emph{energy-selective filter}: low-energy states
are less costly to stabilize, and increasing $K_s$ widens the energy range
with positive predicted complexity.

\subsection{Global minima}
\label{sec:global}

\begin{figure*}[!tp]
\centering
\includegraphics[width=0.88\textwidth]{geometric_pop_global.pdf}
\caption{\textbf{Binarization and stability of global minima of the OIM.} All panels indicate
theoretical results (orange curves) and experimental results (blue histograms
and markers). Details of experimental results are in Appendix~\ref{app:numerics}
and details of theoretical solutions are in Appendix~\ref{app:order-parameters}.
(a)~Phases $\theta_i$,
(b)~Hessian diagonal $B_{ii}$, and
(c)~Hessian eigenspectrum $P(\lambda)$ at increasing locking strength $K_s$ (top to
bottom).
(d)~Alignment $q_2$, (e)~gap $\lambda_{\min}$,
(f)~effective locking $K_s^{\mathrm{eff}}$ on the binary branch, and
(g)~energy density relative to the binary
ground-state line, $\Delta E=E-E_{\min,\mathrm b}$.
Numerical results represent the lowest minima found, separated in (d--g)
into binary minima (Type~I, blue crosses) and nonbinary minima
(Type~III, blue circles).
In (f), the applied locking $K_s$ is the reference (orange dotted line).
The theoretical binary-minimum onset $K_s^{\Sigma}$ is also indicated
(vertical gray dashed lines).}
\label{fig:pop-global}
\end{figure*}

At weak locking, the predicted global minimum is Type~III, with $q_2<1$ and
energy below the binary ground-state line
$E_{\min,\mathrm b}(K_s)=H_{\min}/N-K_s/2$ (Fig.~\ref{fig:pop-global}).
We estimate this population using a two-step replica-symmetry-breaking
ansatz that accounts for correlations among low-energy states
(Appendix~\ref{app:global-minima}).

Independently of the ansatz, the slope of the minimum energy is
$dE_{\min}/dK_s=-q_2/2$. Integrating up to global binarization gives
\begin{equation}
E_{\min}-E_{\min,\mathrm b}=-\frac12\int_{K_s}^{K_s^{g}}
\bigl[1-q_2(K_s')\bigr]\,dK_s'.
\label{eq:envelope}
\end{equation}
On the stable binary ground-state branch, spectral hardening suppresses
the response of the surrounding oscillators and weakens the reaction,
bringing $K_s^{\mathrm{eff}}$ closer to the applied locking.

Writing $\boldsymbol s=\sin\boldsymbol\theta$, the exact bound
(Appendix~\ref{app:global-minima})
\begin{equation}
E_{\mathrm{tot}}(\boldsymbol\theta)\ge H_{\min}-\frac{NK_s}{2}
+\left(K_s-\frac{\lambda_{\max}(J)}{2}\right)\|\boldsymbol s\|_2^2
\label{eq:global-bound}
\end{equation}
ensures every global minimum is binary for $K_s>\lambda_{\max}(J)/2$,
which approaches unity for SK couplings.

\subsection{Comparison of thresholds}
\label{sec:order}

Combining the cumulative count, individual stability condition, and global
energy bound gives
\begin{equation}
K_s^{\Sigma}\le\min_{\boldsymbol x}K_s^{c}(\boldsymbol\theta_{\boldsymbol x})
\le K_s^{c}(\boldsymbol\theta_{\boldsymbol x_{\mathrm{gs}}})\le K_s^{g}
\le\frac{\lambda_{\max}(J)}{2}.
\label{eq:order}
\end{equation}
The first inequality is a large-$N$, high-probability prediction conditional
on the closure reproducing the disorder-averaged count at exponential
order. The remaining inequalities hold for every instance.

\section{Numerical results and annealing}
\label{sec:results}
\label{sec:schedules}

\begin{figure}[!tbp]
\centering
\includegraphics[width=0.98\columnwidth]{geometric_annealing_trajectory.pdf}
\caption{\textbf{Curvature and local-minimum populations during annealing.}
(a)~Phases along a representative trajectory (gray curves).
(b)~Smallest Hessian eigenvalue $\lambda_{\min}$ (blue squares).
(c)~Ensemble mean decoded Ising energy $H(\boldsymbol x)/N$ on the left axis
(circles, colored by ramp rate as in Figs.~\ref{fig:schedules}--\ref{fig:thresholds})
and alignment $q_2$ on the right axis (black curve).
The large-$N$ SK ground-state energy provides a reference (black dotted line).
(d)~Empirical catalogue complexity lower bounds $\widehat\Sigma_{\mathrm{found}}$
for binary minima (Type~I, blue crosses) and nonbinary minima
(Type~III, blue circles).
The theoretical onset $K_s^{\Sigma}$, the
captured-state threshold $K_s^c(\boldsymbol\theta_{\boldsymbol x_{\mathrm{final}}})$
and the binarization $K_s^{\mathrm{bin}}$ of the representative trajectory
are indicated (vertical gray dashed lines).}
\label{fig:trajectory}
\end{figure}

We compare annealing outcomes with equilibrium-population benchmarks to
test how state selection depends on ramp rate and final locking
(Appendix~\ref{app:numerics}).

We increase the locking strength at a constant rate $v>0$ until it reaches
$K_s^{\max}$, then hold it fixed until the common final time $t_{\max}$:
\begin{equation}
K_s(t)=\min\{vt,K_s^{\max}\},
\qquad 0\le t\le t_{\max}.
\label{eq:saturated-schedule}
\end{equation}
Final phases are decoded as $x_i=\operatorname{sign}\cos\theta_i$.
The quasi-static reference follows a branch of minima with $B\succ0$,
\begin{equation}
\frac{d\boldsymbol\theta^*}{dK_s}=-B^{-1}\sin(2\boldsymbol\theta^*),
\label{eq:adiabatic}
\end{equation}
and descends along the unstable mode when that branch loses
stability~\cite{krzakala2010}.
Local curvature controls this branch motion through the overlap of
soft modes with the forcing
$-\sin(2\boldsymbol\theta^*)$. Binary branches remain fixed as their
spectrum hardens. At finite ramp
rate, positive instantaneous curvature and the discovery of binary minima
can precede completion of phase locking (Fig.~\ref{fig:trajectory}).

Slower ramps approach the quasi-static energy plateau, which remains
above the lowest energies found (Fig.~\ref{fig:schedules}). Even quenches
can select energies below the dominant counted energy at strong locking:
the states reached by descent are not uniformly sampled from the
equilibrium population.

\begin{figure}[!tbp]
\centering
\includegraphics[width=0.9\columnwidth]{geometric_annealing_schedules.pdf}
\caption{\textbf{Protocol dependence of final energies.}
Final decoded Ising energy density $H(\boldsymbol x)/N$ under annealing
(colored circles), quenches (gray triangles), spectral initialization
(gray open squares), and quasi-static evolution (black inverted triangles).
Color denotes ramp rate. Reference curves show the
spectral-rounding level $-2/\pi$ (teal dashed line), the mean lowest Ising energy
found, $\widehat H_{\min}/N$ (black dotted line), and the dominant energy
$\varepsilon_*(K_s^{\max})$ of the annealed binary population (purple curve).
The theoretical binary-minimum onset $K_s^{\Sigma}$ is also indicated
(vertical gray dashed line).}
\label{fig:schedules}
\end{figure}

Most captured binary states lie beyond their energy-resolved onset and
below the dominant counted energy at their stability threshold
(Fig.~\ref{fig:thresholds}). Slower ramps select deeper states with smaller
thresholds.

\begin{figure}[!tbp]
\centering
\includegraphics[width=0.9\columnwidth]{geometric_threshold_order.pdf}
\caption{\textbf{Energy and stability of captured binary states.}
Ising energy density versus stability threshold
$K_s^{c}(\boldsymbol\theta_{\boldsymbol x})$ for annealing
(small circles, colored by ramp rate) and quenches (gray triangles).
Means at each rate are also shown (larger black-outlined circles).
The energy-resolved onset $K_s^{\Sigma}(\varepsilon)$ (gray dashed curve)
has minimum $K_s^{\Sigma}$ (vertical gray dashed line).
Negative predicted complexity (gray shading) has the conditional
exclusion interpretation of Sec.~\ref{sec:minima}.
The dominant energy $\varepsilon_*(K_s)$ (purple curve) is evaluated
at locking equal to the horizontal coordinate.
The large-$N$ ground-state energy $H_{\min}/N$ provides a reference
(black dotted line).}
\label{fig:thresholds}
\end{figure}

\section{Discussion}
\label{sec:discussion}

The theory links the abundance of binary minima to their energy and
stability. Low-energy states are less costly to stabilize, while newly
stabilized states keep the counted population marginal even as individual
states harden. These equilibrium benchmarks constrain the states available
to annealing without determining their capture probabilities or final energies.

The population predictions rely on approximate counting and response laws.
Agreement with bulk spectra does not by itself validate the predicted
onset of binary minima. Deviations remain for nonbinary minima at
intermediate locking, and global-minimum estimates depend on the assumed
correlations among states. The individual stability criterion and
global-energy bound remain exact.

A positive binary Hessian gap also guarantees a finite attraction
neighborhood (Appendix~\ref{app:local-attraction}). Connecting this local
geometry to stochastic escape remains a direction for future work.

\begin{acknowledgments}
The figure styling follows that used for the CIM~\cite{yamamura2023}
to facilitate comparison between the two models.
\end{acknowledgments}

\FloatBarrier
\appendix
\section{Equilibrium populations and theory curves}
\label{app:order-parameters}
\label{app:numerics-theory-curves}

The generalized cavity method~\cite{yamamura2023,ghimenti2025} closes the
population Dyson equation with a single-site phase and curvature law.
After deriving the common response equations, we construct these laws by
Kac--Rice counting for nonbinary equilibria, a curvature constraint for
binary minima, and a two-step replica-symmetry-breaking ansatz for global
minima. These laws determine the distributions and bulk spectra in
Figs.~\ref{fig:pop-critical}--\ref{fig:pop-global}.

\subsection{Cavity response and population spectra}
\label{app:single-site}

With oscillator $i$ removed, its cavity field is
$\mathcal H_i=\sum_{j\ne i}J_{ij}e^{\mathrm i\theta_j}$.
In the large-$N$ closure,
$\mathcal H=\mathcal H_c+\mathrm i\mathcal H_s$ has independent, zero-mean
Gaussian components. Reflection $\theta\mapsto-\theta$ diagonalizes their covariance:
\begin{equation}
\mathbb E\mathcal H_c^2=Q_c,\qquad
\mathbb E\mathcal H_s^2=Q_s,\qquad
Q_{c,s}=\tfrac12(1\pm q_2).
\label{eq:op-field}
\end{equation}
The variance profile is
\begin{equation}
\begin{aligned}
NC_{ij}=\tfrac12\bigl[1&+\cos2\theta_i\cos2\theta_j\\
&+\sin2\theta_i\sin2\theta_j\bigr],\qquad i\ne j.
\end{aligned}
\label{eq:op-harmonics}
\end{equation}
For a reflection-symmetric joint phase--curvature law, the sine response
vanishes, leaving the angular resolvent moment
$R_2(z)=N^{-1}\sum_i\cos(2\theta_i)R_{ii}(z)$ alongside $R_0(z)$.
Write $b$ for the single-site Hessian diagonal and
$\boldsymbol w=(1,\cos2\theta)^{\mathsf T}$ for the two even harmonics.
For minima, the dressed curvature $\mathcal D=1/\widehat R_{ii}(0)$ satisfies
\begin{equation}
\begin{gathered}
\mathcal D=b-\tfrac12\bigl[\widehat R_0(0)+\widehat R_2(0)\cos2\theta\bigr],\\
\widehat R_0(0)=\left\langle\frac{1}{\mathcal D}\right\rangle,\qquad
\widehat R_2(0)=\left\langle\frac{\cos2\theta}{\mathcal D}\right\rangle.
\end{gathered}
\label{eq:op-response}
\end{equation}
Brackets denote averages in the counting population. Zero-frequency
resolvents are boundary values at $z=\mathrm i\eta$ as $\eta\downarrow0$;
Eq.~\eqref{eq:op-saddle-response} specifies the saddle continuation.

The cavity reaction modifies the local potential,
\begin{equation}
\begin{gathered}
U(\theta)=-\operatorname{Re}(\mathcal H e^{-\mathrm i\theta})
-\tfrac12K_s^{\mathrm{eff}}\cos2\theta,\\
K_s^{\mathrm{eff}}=K_s-\widehat R_2(0)/2.
\end{gathered}
\label{eq:op-site}
\end{equation}
Solving $dU/d\theta=0$ and $d^2U/d\theta^2=\mathcal D$ expresses the field in terms of phase
and curvature:
\begin{equation}
\mathcal H=e^{\mathrm i\theta}\bigl[\mathcal D
-K_s^{\mathrm{eff}}(2\cos2\theta-\mathrm i\sin2\theta)\bigr].
\label{eq:op-conditioned-field}
\end{equation}

Let $d\mu(\theta,b)$ be the joint
law of phase and diagonal $b$. The two harmonics close
Eq.~\eqref{eq:dyson} as
\begin{equation}
\begin{gathered}
\mathcal G(\theta,b;z)=
\frac{1}{b-z-\tfrac12[\widehat R_0(z)+\widehat R_2(z)\cos2\theta]},\\
\begin{pmatrix}\widehat R_0(z)\\\widehat R_2(z)\end{pmatrix}
=\int d\mu(\theta,b)\,\boldsymbol w(\theta)\mathcal G(\theta,b;z).
\end{gathered}
\label{eq:population-resolvent}
\end{equation}
The physical branch has $\operatorname{Im}\mathcal G>0$ for
$\operatorname{Im}z>0$.

\subsection{Counting critical points and nonbinary minima}
\label{app:counting}

Kac--Rice counting imposes stationarity with the Jacobian $|\det B|$,
restricting minima to $B\succ0$. At $K_s=0$, we fix the global phase and
remove the rotational zero mode.
The map~\eqref{eq:op-conditioned-field} has Jacobian
$d^2\mathcal H=|\mathcal D|\,d\theta\,d\mathcal D$, giving the
single-site weight. Weighting the Gaussian field by equilibrium counts
introduces
\begin{equation}
\mathcal V=\mathcal H-ae^{-\mathrm i\theta}
-\tfrac12k_0e^{\mathrm i\theta}.
\label{eq:op-shifted-field}
\end{equation}
Here $a$ biases the cosine and sine components oppositely, while $k_0/2$
shifts the field along the phase direction. The multipliers
$\boldsymbol k=(k_0,k_2)^{\mathsf T}$ enforce collective stability.
These shifts select the population and supplement the cavity reaction in $U$.
With $\mathcal V_c=\operatorname{Re}\mathcal V$ and
$\mathcal V_s=\operatorname{Im}\mathcal V$, the nonbinary counting
functional~\cite{ghimenti2025} is
\begin{equation}
\begin{aligned}
\Sigma={}&-\tfrac12\gamma q_2-a^2-\tfrac14k_0^2
+\bigl(a+\tfrac12k_2\bigr)\widehat R_2(0)\\
&+\ln\!\int\!\frac{d\theta\,d\mathcal D\,|\mathcal D|}{2\pi\sqrt{Q_cQ_s}}
\exp\!\Big[-\frac{\mathcal V_c^2}{2Q_c}-\frac{\mathcal V_s^2}{2Q_s}\\
&\hspace{6.5em}+\frac\gamma2\cos2\theta
-\frac{\boldsymbol k\cdot\boldsymbol w}{2\mathcal D}\Big].
\end{aligned}
\label{eq:op-potential}
\end{equation}
The angle spans $[0,2\pi)$; $\mathcal D$ spans $\mathbb R$ for critical
points and $(0,\infty)$ for minima. The normalized integrand defines the
population. For $|q_2|<1$, its parameters satisfy
\begin{equation}
\partial_{q_2}\Sigma=\partial_a\Sigma=\partial_\gamma\Sigma=0,
\label{eq:op-stationarity}
\end{equation}
together with Eq.~\eqref{eq:op-response} and the stability condition below.
The multiplier $\gamma$ fixes the alignment; the energy
is $E=-\tfrac12\langle b\rangle+\tfrac12K_s q_2$.

Setting $\boldsymbol k=0$ counts all roots.
The symmetry-selected Type~III saddle has $q_2=\gamma=0$,
purely imaginary $\widehat R_0(0)$, and real $\widehat R_2(0)$.
The determinant and response use the boundary-value prescription
of the counting construction~\cite{ghimenti2025},
\begin{equation}
\begin{gathered}
\mathcal D\mapsto\mathcal D-\tfrac{\mathrm i}{2}\operatorname{Im}\widehat R_0(0),\\
\Sigma\mapsto\Sigma-\tfrac14\bigl[\operatorname{Im}\widehat R_0(0)\bigr]^2.
\end{gathered}
\label{eq:op-saddle-response}
\end{equation}
Integration in Eq.~\eqref{eq:op-potential} remains over real $\mathcal D$.
Only the determinant weight and reciprocal response factors receive the
complex shift; the field in Eq.~\eqref{eq:op-conditioned-field} is evaluated
before it.
The total critical-point count adds the exact Type~I contribution to the
Type~III integral.

Beyond $\mathcal D>0$, minima require collective stability. The
nonnegative, reflection-invariant response kernel admits an even leading
mode, giving
\begin{equation}
\mathsf M=\frac12\left\langle
\mathcal D^{-2}\boldsymbol w\boldsymbol w^{\mathsf T}\right\rangle,
\qquad \lambda_{\max}(\mathsf M)\le1.
\label{eq:op-stability-matrix}
\end{equation}
The marginal Type~III branch solves $\mathsf M\boldsymbol k=\boldsymbol k$
together with Eqs.~\eqref{eq:op-response} and~\eqref{eq:op-stationarity}.
We follow it from $K_s=0$ to its first fold, which does not establish
disappearance of nonbinary minima or a merger at $q_2=1$.

\subsection{Binary minima and the spectral constraint}
\label{app:typical-populations}

The Ising gauge symmetry $J\mapsto GJG$ gives every binary configuration
the same disorder law. Conditioning on $H=N\varepsilon$ separates the
common Gaussian mean:
\begin{equation}
GJG=V-\frac{2\varepsilon}{N-1}
(\boldsymbol1\boldsymbol1^{\mathsf T}-I),\qquad
\sum_{i<j}V_{ij}=0.
\label{eq:binary-gaussian-conditioning}
\end{equation}
The centered Gaussian law of $V$ is independent of $\varepsilon$.
For $K_s>0$, the uniform Hessian mode has eigenvalue $2K_s$;
the transverse spectrum is that of $\operatorname{diag}(V\boldsymbol1)-V$
restricted to $\boldsymbol1^\perp$, shifted by
$2[K_s-N\varepsilon/(N-1)]$. Thus the large-$N$ stability cost depends on
$s=K_s-\varepsilon$ and corrects the Gaussian counting exponent
$\ln2-\varepsilon^2$.

Parameterize the binary Dyson equation~\eqref{eq:binary-resolvent} below
the spectrum by $u=z+\widehat R_0(z)-2K_s$:
\begin{equation}
z(u)=u+2K_s-\frac1N\sum_i\frac{1}{h_i-u},\qquad u<\min_i h_i.
\label{eq:binary-edge-parameter}
\end{equation}
The lower edge is $\max_u z(u)$~\cite{biane1997}. At a regular edge,
$N^{-1}\sum_i(h_i-u)^{-2}=1$. Requiring a positive edge gives
$K_s>\widehat K_s^c$, where
\begin{equation}
\widehat K_s^{c}(\boldsymbol\theta_{\boldsymbol x})=\frac12\min_{u<\min_ih_i}
\Bigl[\frac1N\sum_i\frac{1}{h_i-u}-u\Bigr].
\label{eq:closure-threshold}
\end{equation}

Let $\pi$ be the law of $\mathcal D=h-u>0$.
Using $\langle h\rangle=-2\varepsilon$, the nonnegative-edge condition becomes
\begin{equation}
\langle\mathcal D\rangle_\pi+\langle\mathcal D^{-1}\rangle_\pi\le2s.
\label{eq:binary-constraint}
\end{equation}
Shifting the Gaussian field reference to $\mathcal D$ gives $\mathcal N(m,1)$ with
$m=-2\varepsilon-u=\langle\mathcal D\rangle_\pi$. Approximating the
statistics of the correlated fields by a Sanov rate and matrix stability
by the edge constraint gives
\begin{equation}
I(s)=\min_{m}\;
\min_{\pi:\,\langle\mathcal D+\mathcal D^{-1}\rangle_\pi\le2s}
\mathrm{KL}\!\left(\pi\,\middle\|\,\mathcal N(m,1)\right).
\label{eq:binary-rate}
\end{equation}
For a finite optimum ($s>1$), the constraint is active, with multiplier
$\kappa(s)>0$. The minimizing density $p_s=d\pi_s/d\mathcal D$ obeys
\begin{equation}
\begin{gathered}
p_s(\mathcal D)\propto
\exp\!\Big[-\frac{(\mathcal D-m)^2}{2}
-\kappa\Big(\mathcal D+\frac1{\mathcal D}\Big)\Big],\qquad\mathcal D>0,\\
m=\langle\mathcal D\rangle_{\pi_s},\qquad
\langle\mathcal D+\mathcal D^{-1}\rangle_{\pi_s}=2s.
\end{gathered}
\label{eq:binary-dual}
\end{equation}
Equation~\eqref{eq:binary-rate} then gives $I(s)$, with envelope derivative
$dI/ds=-2\kappa(s)$. Integration by parts fixes the spectral edge:
\begin{equation}
0=\int_0^\infty \frac{dp_s}{d\mathcal D}\,d\mathcal D
=\kappa(s)\bigl[\langle\mathcal D^{-2}\rangle_{\pi_s}-1\bigr].
\label{eq:binary-marginality}
\end{equation}
The endpoint terms vanish, so the predicted bulk edge is zero.
The same law determines the response and diagonal distribution,
\begin{equation}
\begin{gathered}
\widehat R_0(0;s)=\langle\mathcal D^{-1}\rangle_{\pi_s},\\
P_B(b;s)=p_s\!\left(b-\widehat R_0(0;s)\right).
\end{gathered}
\label{eq:binary-population-spectrum}
\end{equation}
\subsection{Binary complexity and marginality}
\label{app:binary-counts}

At an interior energy maximum of Eq.~\eqref{eq:sigma-min}, the envelope
derivative gives the dominant branch
\begin{equation}
\begin{gathered}
K_s=s-\kappa(s),\qquad \varepsilon_*(K_s)=-\kappa(s),\\
\Sigma_{\min}(K_s)=\ln2-\kappa(s)^2-I(s).
\end{gathered}
\label{eq:binary-dominant-branch}
\end{equation}
At the binary-minimum onset,
\begin{equation}
I(s)+\kappa(s)^2=\ln2.
\label{eq:binary-onset-reduced}
\end{equation}

In the binary gauge, adding $2\delta/N$ to each off-diagonal coupling
shifts the transverse spectrum by $2\delta$, as raising $K_s$ by $\delta$
does, while preserving the positive uniform mode. Changing variables in
the Gaussian measure and differentiating at $\delta=0$ yields the exact
identity~\eqref{eq:complexity-identity}.

For the exact finite-$N$ count $e^{N\Sigma_{\min,N}}$, the fraction of
counted states with gap greater than $\ell$ is the ratio of the counts
at $K_s-\ell/2$ and $K_s$,
for $0<\ell<2K_s$. Integrating this survival probability gives
Eq.~\eqref{eq:marginal-gap}, including any atom at zero stability threshold.
If the complexity slope is positive and varies little over a width
$[N\,d\Sigma_{\min,N}/dK_s]^{-1}\ll K_s$, linearizing the exponent near
the upper endpoint and using Eq.~\eqref{eq:complexity-identity} gives the
mean-gap estimate
$1/(N|\langle\varepsilon\rangle_N|)$.

\subsection{Global minima and binarization}
\label{app:global-minima}

We estimate global minima with an $n$-step zero-temperature
replica-symmetry-breaking ansatz~\cite{parisi1980} ($n=2$ for the theory
curves). The local energy $e(\mathcal H)=\min_\theta U(\theta)$ uses
$K_s^{\mathrm{eff}}=K_s-\tau_{\mathrm{gs}}/2$ in Eq.~\eqref{eq:op-site},
with variational reaction parameter $\tau_{\mathrm{gs}}$.
The reflection-symmetric ansatz uses overlap matrices $Q_l$ diagonal in
the cosine and sine components. The field increments $\boldsymbol g=(g_c,g_s)$ obey
\begin{equation}
\begin{gathered}
0=Q_0\preceq\cdots\preceq Q_n=\operatorname{diag}(Q_c,Q_s),\\
\boldsymbol g\sim\mathcal N(0,Q_l-Q_{l-1}),\qquad l=1,\ldots,n.
\end{gathered}
\label{eq:op-overlaps}
\end{equation}
Set $f_n=e$ and $y_l=\lim_{\beta\to\infty}\beta m_l$ for inverse temperature
$\beta$ and replica breakpoints $m_l$. The recursion and energy are
\begin{equation}
\begin{gathered}
f_{l-1}(\mathcal H)=-\frac1{y_l}\ln\mathbb E_{\boldsymbol g}\,e^{-y_lf_l(\mathcal H+g_c+\mathrm i g_s)},\\
E=\operatorname{ext}\Big\{f_0(0)+\sum_{l=1}^n\frac{y_l}4
\operatorname{Tr}(Q_l^2-Q_{l-1}^2)-\frac{q_2\tau_{\mathrm{gs}}}4\Big\},
\end{gathered}
\label{eq:op-rsb}
\end{equation}
The extremum is over $q_2$, $\tau_{\mathrm{gs}}$, $y_l$, and the intermediate
overlaps, with ordered breakpoints. The reaction $\tau_{\mathrm{gs}}$
includes changes of the selected minimum and differs from the within-state
response $\widehat R_2(0)$.

Starting from $\mu_0=\delta_0$, propagate the field law with normalized
Parisi weights:
\begin{equation}
d\mu_l(\mathcal H')=\int d\mu_{l-1}(\mathcal H)\,
e^{-y_l[f_l(\mathcal H')-f_{l-1}(\mathcal H)]}
d\gamma_l(\mathcal H'-\mathcal H),
\label{eq:global-site-law}
\end{equation}
where $\gamma_l$ has covariance $Q_l-Q_{l-1}$. The terminal law $\mu_n$
and minimizing phase specify the population. Writing $p_\xi$ for the
density of $\xi=|\mathcal H|$, the diagonal in the isotropic and binary
limits is
\begin{equation}
b=\begin{cases}
\xi+\tfrac12\langle\xi^{-1}\rangle_{\mu_n}, & K_s=0,\\
\xi+p_\xi(0)+2K_s, & \text{binary branch}.
\end{cases}
\label{eq:global-diagonal-law}
\end{equation}
Here $p_\xi(0)$ accounts for switching between the binary wells.

To obtain the global-energy bound, write $\boldsymbol c=\cos\boldsymbol\theta$
and $\boldsymbol s=\sin\boldsymbol\theta$. Multilinearity gives
$H(\boldsymbol c)\ge H_{\min}$ on $[-1,1]^N$, while
$\boldsymbol s^{\mathsf T}J\boldsymbol s\le\lambda_{\max}(J)\|\boldsymbol s\|^2$.
Together these give Eq.~\eqref{eq:global-bound}.

\section{Numerical methods}
\label{app:numerics}

\subsection{Equilibrium sampling and counting}
\label{app:numerics-catalogues}
\label{app:numerics-critical-counts}
\label{app:numerics-minima-sampling}

Equilibrium catalogues combine root searches, energy descent, and
continuation in $K_s$. At zero locking, the global phase is fixed.
Discrete symmetry copies are identified during sampling and restored in
the counts. Typical catalogue states come from the most populated energy
bin within the modal Morse index~\cite{yamamura2023}. Root-search and
descent histograms retain solver-basin biases.
Figure~\ref{fig:pop-minima}(a--c) uses descent catalogues, whereas
panels~(d--h) target the annealed counting measure defined in
Sec.~\ref{sec:methods}. Type~III minima are sampled by
reversible disorder updates and continuation of the surviving minimum.
For Type~I minima, gauge symmetry fixes $\boldsymbol x=(1,\dots,1)$,
and Gaussian couplings are sampled conditional on $B\succ0$.
Slow mixing near the Type~III fold limits precision.

Critical-point counts use population annealing near zero gradient and
reweighting by $|\det B|$. For binary minima, integrating
Eq.~\eqref{eq:complexity-identity} gives the finite-$N$ complexity below
a strong-locking anchor, where stable fractions are measured directly.
Gap averages use the same conditional samples or stable states drawn from
random configurations, with instances weighted by their sampled counts.
The Type~I gap curve in Fig.~\ref{fig:pop-minima}(e) evaluates
Eq.~\eqref{eq:marginal-gap} at $N=192$, replacing $\Sigma_{\min,N}$ by
the large-$N$ approximation $\Sigma_{\min}$.

Figures~\ref{fig:pop-critical}(h) and~\ref{fig:pop-minima}(h) compare
$K_s^{\mathrm{eff}}=K_s-\operatorname{Re}R_2(i\eta)/2$, with $\eta=0.12$
regularizing near-zero modes in both theory and numerics. Numerical
samples use $N=100$ for critical points and Type~I minima and $N=80$
for Type~III minima.

\subsection{Lowest-energy states}
\label{app:numerics-larger-minima}
\label{app:numerics-thresholds}
\label{sec:results-thresholds}

Global-minimum estimates are the lowest states found by repeated
minimization; optimality is not certified.
Figure~\ref{fig:pop-global} uses $N=100$ in (a--c) and $N=32$, $100$, and
$128$ in (d--g).
Panel~(g) measures energy relative to the binary line of the lowest Ising
state found in each instance. For the annealing experiments, simulated
annealing provides the numerical reference $\widehat H_{\min}/N$ in
Fig.~\ref{fig:schedules}.

The gap curve in Fig.~\ref{fig:pop-global}(e) averages over $N=32$ instances
whose lowest minimum found is binary. Panel~(f) plots
$K_s^{\mathrm{eff}}=K_s-R_0(0)/2$ for $N=100$ binary branches, using
inverse-Hessian traces (blue) and the scalar Dyson closure with measured
diagonals (orange) on its physical real branch. The zero-locking response
is omitted because of the rotational zero mode.

\subsection{Annealing protocols}
\label{app:numerics-annealing}

Annealing protocols use the same instances across ramp rates and final
locking strengths. At zero locking, decoding retains the phase frame of
the initial condition.
Figures~\ref{fig:schedules} and \ref{fig:thresholds} use $N=400$;
the energy--threshold comparison fixes $K_s^{\max}=1$.
The spectral-initialization reference descends from the leading eigenvector
of $J$.

Figure~\ref{fig:trajectory}(a,b) follows a prespecified member of an ensemble
of 128 trajectories on one $N=100$ instance. Cycle axes use
$\omega_0/K_c=1$, so one cycle is $2\pi$ units of rescaled time.
The binarization marker $K_s^{\mathrm{bin}}=K_s(t_{\mathrm{bin}})$ marks
the first time all phases remain within $10^{-2}$ radians of $0$ or $\pi$
for the rest of the ramp and hold. Panel~(c) reports means and standard
errors over initial conditions.

In Fig.~\ref{fig:trajectory}(d), relaxing ensemble snapshots at fixed
$K_s$ yields $n_\alpha$ distinct minima of type $\alpha=\mathrm{I},\mathrm{III}$,
including restored global phase-shift and reflection copies. The catalogue
complexities $\widehat\Sigma_{\mathrm{found},\alpha}=N^{-1}\ln n_\alpha$
bound this instance's complexity from below; they do not estimate the
annealed complexity. Omitted zero counts do not establish absence of a type.

\subsection{Finite-size analysis and uncertainty}
\label{app:numerics-finite-size}

Sampling uncertainties are standard errors over instances or independent
chains. Uncertainties in the critical-point complexity are propagated
from the mean count.

At fixed $K_s$, Fig.~\ref{fig:type-checks} compares linear fits of $q_2$ in
$(N/32)^{-1/2}$ and $E$ in $(N/32)^{-2/3}$ for uniformly sampled minima
in (a) and lowest-energy states found in (b). The fits use only numerical
data; their intercepts test the theoretical large-$N$ values.

For Fig.~\ref{fig:pop-minima}(d,f,g), we average intercepts from fits in
$N^{-1/2}$ and $N^{-2/3}$. Error bars combine fit uncertainties in
quadrature with half the intercept difference; they exclude systematic
errors from incomplete mixing or incorrect scaling.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.9\columnwidth]{geometric_type_checks.pdf}
\caption{Finite-size checks of the Type~III curves. Alignment
$q_2$ (top) and energy density $E$ (bottom) of (a)~uniformly sampled minima
and (b)~lowest-energy minima found, at the locking strengths listed.
Numerical means (blue markers) are compared with finite-size fits
(blue dotted lines) and theoretical large-$N$ values (orange markers).
Marker shapes distinguish locking strengths.}
\label{fig:type-checks}
\end{figure}

\FloatBarrier
\section{Attraction-radius estimate for SK weights}
\label{app:local-attraction}

For a fixed SK instance, we adapt the sine-bound construction of
Theorem~7~\cite{cheng2024} to the signed weights $w_{ij}=J_{ij}x_ix_j$
around a binary minimum
$\boldsymbol\theta_{\boldsymbol x}$. For $0<\beta<1$, define
$w_{ij}^{(\beta)}=\frac{\sin(\beta\pi)}{\beta\pi}\max(w_{ij},0)+\min(w_{ij},0)$ and the symmetric
matrix
\begin{equation}
Q_{ij}(\beta)=
\begin{cases}
-4\dfrac{\sin(\beta\pi)}{\beta\pi}K_s-2\displaystyle\sum_{k\ne i}w_{ik}^{(\beta)}, & i=j,\\[3pt]
2w_{ij}^{(\beta)}, & i\ne j.
\end{cases}
\label{eq:weighted-attraction}
\end{equation}
For any $\beta$ such that $Q(\beta)\prec0$, the ball
\begin{equation}
\mathcal B_{\boldsymbol x}(\beta)
=\left\{\boldsymbol\theta:
\|\boldsymbol\theta-\boldsymbol\theta_{\boldsymbol x}\|_2
<\frac{\beta\pi}{2}\right\}
\label{eq:attraction-radius}
\end{equation}
in local phase coordinates is forward invariant and contained in the
attraction domain of $\boldsymbol\theta_{\boldsymbol x}$. As
$\beta\downarrow0$, $Q(\beta)\to-2B(\boldsymbol\theta_{\boldsymbol x})$,
so every strictly stable binary state admits a positive certified radius.

\bibliography{geometric_kuramoto_annealing}
\end{document}

%% file: oim_phase_diagram.tex
%
\begin{tikzpicture}[
  x=1cm, y=1cm,
  font=\normalsize,
  inaxis/.style={-{Stealth[length=1.6mm, width=1.2mm]}, black!42, line width=0.7pt},
  softwell/.style={line width=1.1pt, dash pattern=on 2.5pt off 1.7pt},
  rigidwell/.style={line width=1.2pt},
]
\def\xOne{4.05}
\def\xMax{16.2}
\def\yMax{4.65}

\tikzset{lockingboundary/.style={draw=black!55, line width=0.75pt,
  dash pattern=on 2.775pt off 1.2pt}}
\draw[lockingboundary] (\xOne,0) -- (\xOne,\yMax);
\def\xTwo{8.10}
\draw[lockingboundary] (\xTwo,0) -- (\xTwo,3.75);

\draw[-{Stealth[length=3.0mm, width=2.2mm]}, black, line width=1.3pt]
  (0,0) -- (\xMax+0.45,0);
\draw[black, line width=0.9pt] (0,-0.08) -- (0,0.08);
\draw[black, line width=0.9pt] (\xOne,-0.08) -- (\xOne,0.08);
\node[below, font=\small] at (0,-0.10) {$0$};
\node[below, font=\small] at (\xOne,-0.10) {$K_s^{\Sigma}$};
\draw[black, line width=0.9pt] (\xTwo,-0.08) -- (\xTwo,0.08);
\node[below, font=\small] at (\xTwo,-0.10) {$K_s^{g}$};
\node[below, font=\large] at (0.5*\xMax,-0.52) {Locking strength $K_s$};

\newcommand{\eqplane}[3]{%
  \draw[inaxis] (#1,#2) -- (#1+2.55,#2);
  \draw[inaxis] (#1,#2) -- (#1,#2+2.45);
  \draw[black!22, line width=0.6pt, densely dotted] (#1+1.80,#2) -- (#1+1.80,#2+2.30);
  \draw[black!42, line width=0.6pt] (#1+1.80,#2-0.07) -- (#1+1.80,#2+0.07);
  \node[below, font=\scriptsize, text=black!55] at (#1+1.80,#2-0.05) {$1$};
  \ifnum#3=1
    \node[right, font=\scriptsize, text=black!55] at (#1+2.55,#2) {$q_2$};
    \node[above, font=\scriptsize, text=black!55] at (#1,#2+2.45) {$E$};
  \fi
}
\newcommand{\softwell}[3]{%
  \draw[softwell, #1]
    (#2-0.38, #3+0.44) parabola bend (#2, #3) (#2+0.38, #3+0.44);
  \fill[#1] (#2, #3) circle (1.1pt);
}
\newcommand{\rigidwell}[3]{%
  \draw[rigidwell, #1]
    (#2-0.24, #3+0.54) parabola bend (#2, #3) (#2+0.24, #3+0.54);
  \fill[#1] (#2, #3) circle (1.1pt);
}

\node[black, font=\small, anchor=north west] at (0.14,\yMax-0.10) {(a)};
\eqplane{0.75}{0.75}{1}
\softwell{black}{1.70}{0.95}
\softwell{black!50}{1.40}{2.05}
\node[black, font=\scriptsize, anchor=west] at (2.15,1.13) {III};
\node[black!55, font=\scriptsize, anchor=west] at (1.85,2.23) {III};
\node[black, font=\normalsize, align=center] at (2.025,4.18) {weak locking};

\node[black, font=\small, anchor=north west] at (\xOne+0.14,\yMax-0.10) {(b)};
\node[black, font=\normalsize, align=center] at (10.125,4.18) {strong locking};

\eqplane{4.80}{0.75}{1}
\softwell{black!50}{5.55}{2.40}
\softwell{black!50}{6.60}{1.65}
\softwell{black}{6.30}{0.95}
\node[black!55, font=\scriptsize, anchor=west] at (6.00,2.58) {III};
\node[black!55, font=\scriptsize, anchor=west] at (7.05,1.83) {I};
\node[black, font=\scriptsize, anchor=west] at (6.75,1.13) {III};

\eqplane{8.85}{0.75}{1}
\softwell{black!50}{9.95}{2.40}
\softwell{black!50}{10.65}{1.65}
\rigidwell{black}{10.65}{0.95}
\node[black!55, font=\scriptsize, anchor=east] at (9.50,2.58) {III};
\node[black!55, font=\scriptsize, anchor=west] at (11.10,1.83) {I};
\node[black, font=\scriptsize, anchor=west] at (11.10,1.13) {I};

\eqplane{12.90}{0.75}{1}
\softwell{black!50}{14.70}{1.85}
\rigidwell{black}{14.70}{0.95}
\node[black!55, font=\scriptsize, anchor=west] at (15.15,2.03) {I};
\node[black, font=\scriptsize, anchor=west] at (15.15,1.13) {I};

\end{tikzpicture}